\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Dickson's Lemma, Noetherian Rings, and Hilbert's Basis Theorem in Lean~4: A Self-Contained Zero-Import Formalization}
\author{Contributed by Jaden Wong}
\date{December 27, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{HilbertBasis.lean}, namespace \texttt{HilbertBasis}, 2{,}133 lines, 87{,}849 bytes, 227 top-level declarations) developing the core foundations of commutative Noetherian algebra, Hilbert's Basis Theorem, and Dickson's Lemma solely over Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{admit}s, no \texttt{native\_decide}, no \texttt{unsafe}, and no custom axioms. We machine-check: (i)~commutative rings with unity (\texttt{CommRing}), ring homomorphisms, natural powers, and finite indexed sums (\texttt{rangeSum}) from scratch; (ii)~ideals, inductive finite-list spans (\texttt{InSpan}, \texttt{spanList}), and unions of ascending chains (\texttt{chainUnion}); (iii)~the full equivalence of the three classical Noetherian conditions (every ideal is finitely generated, the ascending chain condition, and the maximal condition) together with the absence of infinite strictly ascending chains (\texttt{noetherian\_tfae}); (iv)~the univariate polynomial ring \texttt{Poly R} represented as eventually zero coefficient sequences with addition, Cauchy multiplication, constant embedding \texttt{C}, indeterminate \texttt{X}, monomials, degree (\texttt{natDegree}), leading coefficient (\texttt{leadingCoeff}), functorial coefficient maps, and evaluation homomorphisms; (v)~Hilbert's Basis Theorem (\texttt{hilbert\_basis}: \texttt{IsNoetherian R -> IsNoetherian (Poly R)}) via stabilizing leading-coefficient ideals, and its multivariate extension (\texttt{hilbert\_basis\_mv}) to iterated polynomial rings \texttt{IterPoly R k}; (vi)~Dickson's Lemma on $\mathbb{N}^k$ under the componentwise partial order in sequence, finite-basis, finite-antichain, monomial-ideal, and finite-minimal-elements forms; and (vii)~concrete corollaries proving that $\mathbb{Z}$ is a PID and that $\mathbb{Z}$, $\mathbb{Z}[X]$, $\mathbb{Z}[X, Y]$, and $\mathbb{Z}[X_1, \dots, X_k]$ are Noetherian, paired with a direct-limit construction of the infinite-variable polynomial ring $R[X_0, X_1, \dots]$ (\texttt{InfPoly R}) and a proof that it is non-Noetherian for every nontrivial commutative ring $R$ (in particular $\mathbb{Z}[X_0, X_1, \dots]$). All 30 audited declarations compile under Lean~4.37.1 with exit code~0, zero errors, zero warnings, and only standard Lean axioms (24 using \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; 2 using \texttt{propext} and \texttt{Quot.sound}; 2 using \texttt{propext}; and 2 using no axioms at all).
\end{abstract}


\section{Introduction}
Hilbert's Basis Theorem (1890) \cite{hilbert1890} and Dickson's Lemma (1913) \cite{dickson1913} are two cornerstones of commutative algebra and computational algebraic geometry \cite{cox2015,atiyah1969,eisenbud1995}. The former establishes that adjoining an indeterminate to a Noetherian commutative ring preserves the Noetherian property, yielding finite bases for polynomial ideals in any finite number of variables; the latter guarantees that every subset of $\mathbb{N}^k$ under the componentwise partial order contains a finite subset generating its upward closure, powering finite-basis results for monomial ideals and termination of Gr\"obner basis computations.

This manuscript accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{HilbertBasis.lean}, namespace \texttt{HilbertBasis}). Every definition, algebraic identity, order-theoretic argument, and theorem is verified directly by the Lean~4.37.1 kernel \cite{moura2021} using only Lean's core library---with no Mathlib, no \texttt{sorry}s, no \texttt{admit}s, no \texttt{native\_decide}, no \texttt{unsafe}, and no custom axioms. Beyond proving the positive theorems, we also verify exactness of the finiteness hypothesis by constructing the direct limit $R[X_0, X_1, \dots]$ and proving that it fails to be Noetherian for every nontrivial commutative ring~$R$. The complete verification log and \texttt{\#print axioms} audit of 30 key declarations are provided in \texttt{anc/verification.log}.

\section{Commutative Rings, Ideals, and Finite Spans}
\label{sec:rings}

We define a commutative ring with unity as a typeclass \texttt{CommRing} with operations $+, 0, -, \cdot, 1$ and the ten standard axioms (associativity, identity, left inverse, and commutativity of $+$; associativity, identity, and commutativity of $\cdot$; and left distributivity). From these we derive right distributivity, cancellation laws, absorption ($0 \cdot a = a \cdot 0 = 0$), negation/subtraction identities, natural-number powers (\texttt{rpow}), and finite indexed sums \texttt{rangeSum n f} $= \sum_{i=0}^{n-1} f(i)$. Key \texttt{rangeSum} lemmas---linearity (\texttt{rangeSum\_add}, \texttt{rangeSum\_mul\_left}, \texttt{rangeSum\_mul\_right}), single-term evaluation (\texttt{rangeSum\_single}), zero-extension (\texttt{rangeSum\_ext\_above}), Fubini swapping (\texttt{rangeSum\_swap}), and reversal (\texttt{rangeSum\_reverse})---eliminate all dependence on external \texttt{Finset} libraries.

We also define ring homomorphisms \texttt{RingHom} preserving $0, 1, +, \cdot$, deriving preservation of negation, subtraction, \texttt{rangeSum}, and \texttt{rpow}, along with identity (\texttt{RingHom.id}) and composition (\texttt{RingHom.comp}).

\begin{definition}[Ideals and Finite-List Spans]
An \emph{ideal} (\texttt{Ideal R}) over a commutative ring $R$ is a predicate \texttt{carrier : R -> Prop} containing $0$ and closed under addition and left multiplication by arbitrary elements of $R$. Ideals are ordered by inclusion $I \le J \iff \forall x,\, x \in I \to x \in J$, with strict inclusion $I < J \iff I \le J \land J \not\le I$, and satisfy extensionality (\texttt{Ideal.ext}). For any finite list $g_1, \dots, g_m \in R$, we define \texttt{InSpan gs : R -> Prop} inductively by:
\begin{enumerate}
\item $\mathrm{InSpan}\,gs\,0$;
\item if $g \in gs$, $r \in R$, and $\mathrm{InSpan}\,gs\,x$, then $\mathrm{InSpan}\,gs\,(r g + x)$.
\end{enumerate}
The resulting ideal is denoted \texttt{spanList gs}. An ideal $I$ is \emph{finitely generated} (\texttt{IsFG I}) if $I = \mathrm{spanList}\,gs$ for some list $gs$.
\end{definition}

Using the inductive predicate \texttt{InSpan} makes closure under addition (\texttt{InSpan.add}), left scaling (\texttt{InSpan.mul\_left}), monotonicity (\texttt{InSpan.mono}), and the universal property (\texttt{spanList\_le\_iff}: $\mathrm{spanList}\,gs \le I \iff \forall g \in gs,\, g \in I$) completely elementary. Notably, both \texttt{spanList\_le\_iff} and the head-unfolding characterization \texttt{spanList\_cons\_eq} ($x \in \mathrm{spanList}\,(a :: gs) \iff \exists r, y,\, y \in \mathrm{spanList}\,gs \land x = r a + y$) require \emph{no axioms at all}. We also define the zero ideal (\texttt{bot}), the unit ideal (\texttt{top}), and the directed union \texttt{chainUnion c hc} of any ascending chain $c_0 \le c_1 \le \cdots$ of ideals, proving that any finite list contained in \texttt{chainUnion c hc} lies in a single stage $c_N$ (\texttt{chainUnion\_exists\_bound}).

\section{Equivalence of the Three Noetherian Conditions}
\label{sec:noetherian}

For a commutative ring $R$, we define four standard properties:
\begin{itemize}
\item \texttt{IsNoetherianFG R}: every ideal $I$ of $R$ is finitely generated.
\item \texttt{IsNoetherianACC R}: every ascending chain $c_0 \le c_1 \le \cdots$ of ideals stabilizes ($\exists N, \forall n \ge N,\, c_n = c_N$).
\item \texttt{IsNoetherianMax R}: every nonempty family $\mathcal{F}$ of ideals has a maximal element $M \in \mathcal{F}$ ($\forall J \in \mathcal{F},\, M \le J \to J = M$).
\item \texttt{NoStrictAscChain R}: there exists no infinite strictly ascending chain $c_0 < c_1 < \cdots$ of ideals.
\end{itemize}

\begin{theorem}[Equivalence of Noetherian Conditions, \texttt{noetherian\_tfae}]
For every commutative ring $R$, the conditions \texttt{IsNoetherianFG R}, \texttt{IsNoetherianACC R}, \texttt{IsNoetherianMax R}, and \texttt{NoStrictAscChain R} are pairwise equivalent.
\end{theorem}
\begin{proof}
(\emph{FG $\Rightarrow$ ACC}, \texttt{noetherianFG\_implies\_ACC}) Given an ascending chain $c$, form $U = \bigcup_n c_n$ (\texttt{chainUnion}). By \texttt{IsNoetherianFG}, $U = \mathrm{spanList}\,gs$ for some finite list $gs$. By \texttt{chainUnion\_exists\_bound}, $gs \subseteq c_N$ for some $N$. Hence for all $n \ge N$, $c_n \le U = \mathrm{spanList}\,gs \le c_N \le c_n$, giving $c_n = c_N$.

(\emph{ACC $\Rightarrow$ Max}, \texttt{noetherianACC\_implies\_Max}) Suppose a nonempty family $\mathcal{F}$ containing $I_0$ has no maximal element. Then every $M \in \mathcal{F}$ admits a strictly larger $J \in \mathcal{F}$ with $M < J$. Iterating via \texttt{Classical.choose} and \texttt{Nat.rec} produces a strictly ascending chain in $\mathcal{F}$, contradicting \texttt{IsNoetherianACC} at $N$ and $N + 1$.

(\emph{Max $\Rightarrow$ FG}, \texttt{noetherianMax\_implies\_FG}) Given an ideal $I$, let $\mathcal{F} = \{J \mid J \le I \land \mathrm{IsFG}\,J\}$. This family is nonempty since \texttt{bot} $\in \mathcal{F}$. Let $M = \mathrm{spanList}\,gs$ be a maximal element of $\mathcal{F}$. If there existed $a \in I \setminus M$, then $M' = \mathrm{spanList}\,(a :: gs)$ would satisfy $M \le M' \le I$ and $\mathrm{IsFG}\,M'$, so maximality forces $M' = M$ and hence $a \in M$, a contradiction. Thus $M = I$.

(\emph{ACC $\Leftrightarrow$ NoStrictAscChain}, \texttt{noetherianACC\_iff\_noStrictAscChain}) The forward implication is immediate. Conversely, if an ascending chain $c$ fails to stabilize, then every $N$ admits $n > N$ with $c_N < c_n$; iterating this choice yields a strictly ascending subsequence.
\end{proof}

Throughout the remainder of the formalization we set \texttt{abbrev IsNoetherian R := IsNoetherianFG R}.

\section{Univariate Polynomial Ring \texttt{Poly R}}
\label{sec:poly}

\begin{definition}[Polynomial Representation]
A univariate polynomial over $R$ (\texttt{Poly R}) consists of a coefficient sequence \texttt{coeff : Nat -> R} together with a support bound \texttt{bounded : exists N, forall n, N <= n -> coeff n = 0}.
\end{definition}

This representation gives immediate extensionality (\texttt{Poly.ext}: two polynomials are equal iff all their coefficients agree) with no quotient or normalization boilerplate. We define \texttt{zero}, \texttt{one}, constant embedding \texttt{C : R -> Poly R}, indeterminate \texttt{X}, monomials \texttt{monomial r d}, pointwise addition and negation, and Cauchy multiplication:
\[
(p \cdot q)_n = \sum_{i=0}^{n} p_i \, q_{n-i}
\quad (\text{\normalfont\texttt{mulCoeff p q n}}).
\]
Using \texttt{rangeSum\_reverse} and \texttt{rangeSum\_swap} (splitting the triangular index region $0 \le i \le k \le n$), we prove commutativity (\texttt{mul\_comm\_coeff}) and associativity (\texttt{mul\_assoc\_coeff}) of multiplication and establish the \texttt{CommRing (Poly R)} instance (\texttt{polyCommRing}). We verify that \texttt{C} is an injective ring homomorphism (\texttt{CHom}, \texttt{C\_injective}), prove the shift identities \texttt{coeff\_X\_mul}, \texttt{coeff\_X\_rpow}, and \texttt{coeff\_X\_rpow\_mul}, and confirm \texttt{monomial\_eq\_C\_mul\_X\_rpow}: $\mathrm{monomial}\,r\,d = C(r) \cdot X^d$.

For degree theory, we define $\mathrm{HasDeg}\,p\,d \iff p_d \ne 0 \land \forall n > d,\, p_n = 0$, prove existence for nonzero polynomials by downward induction from a support bound (\texttt{exists\_hasDeg\_of\_ne\_zero}) and uniqueness (\texttt{hasDeg\_unique}), and define \texttt{natDegree p} (equal to $0$ when $p = 0$) and \texttt{leadingCoeff p := p.coeff p.natDegree}. We establish the degree inequalities for addition (\texttt{natDegree\_add\_le}), subtraction (\texttt{natDegree\_sub\_le}), constant scaling (\texttt{natDegree\_C\_mul\_le}), and multiplication by $X^k$ (\texttt{natDegree\_X\_rpow\_mul\_le}).

Finally, we define the functorial coefficient map \texttt{mapHom : RingHom R S -> RingHom (Poly R) (Poly S)} satisfying \texttt{map\_C} and \texttt{map\_X}, and polynomial evaluation \texttt{evalHom x : RingHom (Poly R) R} satisfying \texttt{eval\_C}, \texttt{eval\_X}, \texttt{eval\_add}, and \texttt{eval\_mul}.

\section{Hilbert's Basis Theorem}
\label{sec:hbt}

For any ideal $I$ of $\mathrm{Poly}\,R$ and each $d \in \mathbb{N}$, define the $d$-th leading-coefficient set:
\[
L_d(I) = \{r \in R \mid r = 0 \lor \exists f \in I,\; \mathrm{natDegree}(f) \le d \land f_d = r\}.
\]
We prove that $L_d(I)$ is an ideal of $R$ (\texttt{leadIdeal I d}) and that multiplying witnesses by $X$ gives an ascending chain $L_d(I) \le L_{d+1}(I)$ (\texttt{leadIdeal\_mono}).

\begin{lemma}[Lifted Generator Approximation, \texttt{liftGenerators\_span\_approx}]
Suppose $k \le d$, $gs$ is a finite list in $L_k(I)$, and $G$ is a finite list of polynomials of degree $\le k$ such that every nonzero $g \in gs$ equals $f_k$ for some $f \in G$. Then for every $r \in \mathrm{spanList}\,gs$, there exists $q \in \mathrm{spanList}\,G$ with $\mathrm{natDegree}(q) \le d$ and $q_d = r$.
\end{lemma}
\begin{proof}
By induction on \texttt{InSpan gs r}. For $r = 0$, take $q = 0$. For $r = c g + x$, if $g = 0$ reuse the induction hypothesis; otherwise pick $f \in G$ with $f_k = g$, form $\mathrm{term} = C(c) \cdot (X^{d-k} \cdot f) \in \mathrm{spanList}\,G$, verify $\mathrm{natDegree}(\mathrm{term}) \le (d - k) + k = d$ and $\mathrm{term}_d = c g$, and return $\mathrm{term} + q$.
\end{proof}

\begin{theorem}[Hilbert's Basis Theorem, \texttt{hilbert\_basis}]
If $R$ is a Noetherian commutative ring, then $\mathrm{Poly}\,R$ is Noetherian.
\end{theorem}
\begin{proof}
Let $I$ be any ideal of $\mathrm{Poly}\,R$. By \texttt{noetherianFG\_implies\_ACC}, the ascending chain $d \mapsto L_d(I)$ stabilizes at some $N \in \mathbb{N}$. For each $k \le N$, choose a finite generating list $gs_k$ of $L_k(I)$ (using \texttt{IsNoetherian R}) and apply \texttt{liftGenerators} to obtain a finite list $G_k \subseteq I$ of polynomials of degree $\le k$ realizing every nonzero generator in $gs_k$. Let $G = \bigcup_{k=0}^{N} G_k \subseteq I$ (concatenated via \texttt{buildList N}).

We prove by induction on $d$ that every $f \in I$ with $\mathrm{natDegree}(f) \le d$ belongs to $\mathrm{spanList}\,G$:
\begin{itemize}
\item For $d = 0$, $f_0 \in L_0(I) = \mathrm{spanList}\,gs_0$. By \texttt{liftGenerators\_span\_approx} there is $q \in \mathrm{spanList}\,G_0 \subseteq \mathrm{spanList}\,G$ with $\mathrm{natDegree}(q) \le 0$ and $q_0 = f_0$, so $f = q \in \mathrm{spanList}\,G$.
\item For $d + 1$, let $k = \min(d + 1, N)$. By stabilization at $N$, $f_{d+1} \in L_{d+1}(I) = L_k(I) = \mathrm{spanList}\,gs_k$. By \texttt{liftGenerators\_span\_approx} (with $k \le d + 1$), there exists $q \in \mathrm{spanList}\,G_k \subseteq \mathrm{spanList}\,G$ with $\mathrm{natDegree}(q) \le d + 1$ and $q_{d+1} = f_{d+1}$. Since $q \in I$, the difference $f - q \in I$ has coefficient $0$ in all degrees $\ge d + 1$, so $\mathrm{natDegree}(f - q) \le d$. By the induction hypothesis, $f - q \in \mathrm{spanList}\,G$, and therefore $f = (f - q) + q \in \mathrm{spanList}\,G$.
\end{itemize}
Thus $I = \mathrm{spanList}\,G$, establishing that $\mathrm{Poly}\,R$ is Noetherian.
\end{proof}

To iterate Hilbert's Basis Theorem without dependent typeclass diamonds, we bundle each stage with its \texttt{CommRing} instance in \texttt{IterPolyBundle R k}, define \texttt{IterPoly R k := (IterPolyBundle R k).1}, and deduce \texttt{hilbert\_basis\_mv}: if $R$ is Noetherian, then \texttt{IterPoly R k} is Noetherian for every $k \in \mathbb{N}$.

\section{Dickson's Lemma and Monomial Ideals}
\label{sec:dickson}

Write $\mathrm{MultiIdx}\,k := \mathrm{Fin}\,k \to \mathbb{N}$ with the componentwise partial order $\mathrm{mle}\,a\,b \iff \forall i,\, a(i) \le b(i)$ (verified reflexive, transitive, and antisymmetric).

\begin{lemma}[Monotone Subsequence in $\mathbb{N}$, \texttt{exists\_nondec\_subseq}]
Every sequence $g : \mathbb{N} \to \mathbb{N}$ admits a strictly increasing map $\varphi : \mathbb{N} \to \mathbb{N}$ such that $g(\varphi(n)) \le g(\varphi(n + 1))$ for all $n$.
\end{lemma}
\begin{proof}
Call $n$ a \emph{peak} if $g(m) < g(n)$ for all $m > n$. If infinitely many peaks existed, selecting an increasing sequence of peaks would produce a strictly decreasing sequence of natural numbers, violating $g(p_k) + k \le g(p_0)$ at $k = g(p_0) + 1$. Hence there is a threshold $N$ with no peaks $n \ge N$, so every $n \ge N$ admits $m > n$ with $g(n) \le g(m)$. Iterating from $N$ yields $\varphi$.
\end{proof}

\begin{theorem}[Dickson's Lemma]
For every $k \in \mathbb{N}$:
\begin{enumerate}
\item (\emph{Sequence form}, \texttt{dickson\_seq}) Every sequence $f : \mathbb{N} \to \mathrm{MultiIdx}\,k$ has indices $i < j$ with $\mathrm{mle}\,(f\,i)\,(f\,j)$.
\item (\emph{Finite basis form}, \texttt{dickson\_fin\_basis}) Every subset $S \subseteq \mathbb{N}^k$ contains a finite list $B$ such that every $a \in S$ satisfies $\mathrm{mle}\,b\,a$ for some $b \in B$.
\item (\emph{Finite antichains}, \texttt{dickson\_antichain}) Every antichain $A \subseteq \mathbb{N}^k$ ($\forall a, b \in A,\, \mathrm{mle}\,a\,b \to a = b$) is enumerated by a finite list $B$.
\item (\emph{Monomial ideals}, \texttt{dickson\_monomial\_ideal}) Every upward-closed subset $I \subseteq \mathbb{N}^k$ (\texttt{MonomialIdeal k}) has a finite generating list $B$ satisfying $a \in I \iff \exists b \in B,\, \mathrm{mle}\,b\,a$.
\item (\emph{Finite minimal elements}, \texttt{dickson\_minimal\_finite}) For every $S \subseteq \mathbb{N}^k$, the set of minimal elements of $S$ is finite.
\end{enumerate}
\end{theorem}
\begin{proof}
We prove (1) by induction on $k$. For $k = 0$, take $i = 0, j = 1$ (vacuously ordered). For $k + 1$, apply \texttt{exists\_nondec\_subseq} to the last coordinate $n \mapsto f(n)(\mathrm{last}\,k)$ to obtain a strictly increasing $\varphi$ along which the last coordinate is non-decreasing. Apply the induction hypothesis to the truncated sequence $n \mapsto f(\varphi(n)) \circ \mathrm{castSucc}$ to obtain $i < j$ with componentwise order on the first $k$ coordinates; non-decreasingness of the last coordinate then yields $\mathrm{mle}\,(f(\varphi(i)))\,(f(\varphi(j)))$ with $\varphi(i) < \varphi(j)$.

For (2), if no finite list in $S$ dominated $S$, we could recursively construct a sequence $f : \mathbb{N} \to \mathbb{N}^k$ in $S$ such that for all $i < j$, $\neg \mathrm{mle}\,(f\,i)\,(f\,j)$, contradicting (1). Items (3)--(5) follow directly from (2) by antisymmetry and upward closure.
\end{proof}

\section{Concrete Corollaries and Non-Noetherian Witness}
\label{sec:corollaries}

We instantiate \texttt{CommRing Int} (\texttt{intCommRing}), prove a self-contained well-ordering principle on $\mathbb{N}$ (\texttt{nat\_exists\_least}), and show that $\mathbb{Z}$ is a principal ideal domain (\texttt{int\_isPrincipal}): every nonzero ideal $I \subseteq \mathbb{Z}$ contains a least positive integer $m$, and Euclidean division shows $I = \mathrm{spanList}\,[m]$. Combining \texttt{int\_isNoetherian} with \texttt{hilbert\_basis} and \texttt{hilbert\_basis\_mv} yields:
\begin{itemize}
\item \texttt{int\_isNoetherian}: $\mathbb{Z}$ is Noetherian;
\item \texttt{intPoly\_isNoetherian}: $\mathbb{Z}[X]$ is Noetherian;
\item \texttt{intPoly2\_isNoetherian}: $\mathbb{Z}[X, Y]$ is Noetherian;
\item \texttt{intIterPoly\_isNoetherian k}: $\mathbb{Z}[X_1, \dots, X_k]$ is Noetherian for every $k \in \mathbb{N}$.
\end{itemize}

To demonstrate that the finite-variable hypothesis in Hilbert's Basis Theorem is essential, we construct the infinite-variable polynomial ring \texttt{InfPoly R} $\cong R[X_0, X_1, X_2, \dots]$ as the direct limit of \texttt{IterPoly R n} along the canonical embeddings \texttt{embedTo R m n : IterPoly R m -> IterPoly R n} ($m \le n$) formed by iterating \texttt{Poly.C}. Because \texttt{Poly.C} is an injective ring homomorphism, \texttt{embedTo} is an injective ring homomorphism satisfying reflexivity and transitivity, making the quotient equivalence relation \texttt{infEqv} a well-behaved setoid (\texttt{infSetoid}) that lifts the ring operations to \texttt{instCommRingInfPoly}.

Let $X_k := \mathrm{infVar}\,k \in \mathrm{InfPoly}\,R$ be the image of \texttt{Poly.X} at stage $k + 1$, and define the ascending chain of ideals $I_n = \mathrm{spanList}\,[X_0, \dots, X_{n-1}]$ (\texttt{infVarIdeal n}). For any point sequence $\mathrm{vals} : \mathbb{N} \to R$, recursive evaluation \texttt{evalIter} commutes with \texttt{Poly.C} and descends to a ring homomorphism \texttt{evalInf vals : RingHom (InfPoly R) R} satisfying $\mathrm{evalInf}\,\mathrm{vals}\,X_k = \mathrm{vals}\,k$ (\texttt{evalInf\_var}).

\begin{theorem}[Non-Noetherian Witness, \texttt{infPoly\_not\_isNoetherian}]
For every nontrivial commutative ring $R$ (i.e., $0 \ne 1$), the ring \texttt{InfPoly R} is not Noetherian. In particular, $\mathbb{Z}[X_0, X_1, \dots]$ is not Noetherian (\texttt{intInfPoly\_not\_isNoetherian}).
\end{theorem}
\begin{proof}
Suppose $I_n$ stabilized at some $N$, so $X_N \in I_{N+1} = I_N$. Consider the evaluation homomorphism \texttt{evalInf vals} with $\mathrm{vals}(N) = 1$ and $\mathrm{vals}(k) = 0$ for $k \ne N$. It annihilates every generator $X_0, \dots, X_{N-1}$ and hence every element of $I_N$, forcing $1 = \mathrm{evalInf}\,\mathrm{vals}\,X_N = 0$ in $R$, contradicting $0 \ne 1$.
\end{proof}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{HilbertBasis.lean} (2{,}133 lines, 87{,}849 bytes, 227 declarations) were verified by Lean~4.37.1 with exit code~0, zero errors, zero warnings, zero imports, zero \texttt{sorry}s, zero \texttt{admit}s, zero \texttt{native\_decide}, zero \texttt{unsafe}, and zero custom axioms. Table~\ref{tab:axioms} lists all 30 \texttt{\#print axioms} declarations recorded verbatim in \texttt{anc/verification.log}: 24 depend on \texttt{[propext, Classical.choice, Quot.sound]}, 2 depend on \texttt{[propext, Quot.sound]}, 2 depend only on \texttt{[propext]}, and 2 (\texttt{Ideal.spanList\_le\_iff} and \texttt{Ideal.spanList\_cons\_eq}) depend on no axioms at all.

\begin{table}[!htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{0.88}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Ideal extensionality & \texttt{Ideal.ext} & \texttt{propext, Quot.sound} \\
Finite span universal prop. & \texttt{Ideal.spanList\_le\_iff} & (none) \\
Finite span cons char. & \texttt{Ideal.spanList\_cons\_eq} & (none) \\
Finite subset in chain union & \texttt{Ideal.chainUnion\_exists\_bound} & \texttt{propext} \\
Noetherian: FG $\Rightarrow$ ACC & \texttt{noetherianFG\_implies\_ACC} & \texttt{propext, Quot.sound} \\
Noetherian: ACC $\Rightarrow$ Max & \texttt{noetherianACC\_implies\_Max} & \texttt{propext, Classical.choice, Quot.sound} \\
Noetherian: Max $\Rightarrow$ FG & \texttt{noetherianMax\_implies\_FG} & \texttt{propext, Classical.choice, Quot.sound} \\
ACC $\Leftrightarrow$ no strict chain & \texttt{noetherianACC\_iff\_noStrictAscChain} & \texttt{propext, Classical.choice, Quot.sound} \\
Full Noetherian equivalence & \texttt{noetherian\_tfae} & \texttt{propext, Classical.choice, Quot.sound} \\
Poly mul. associativity & \texttt{Poly.mul\_assoc\_coeff} & \texttt{propext, Classical.choice, Quot.sound} \\
Constant map injectivity & \texttt{Poly.C\_injective} & \texttt{propext} \\
Exact degree property & \texttt{Poly.hasDeg\_natDegree} & \texttt{propext, Classical.choice, Quot.sound} \\
Evaluation multiplicativity & \texttt{Poly.eval\_mul} & \texttt{propext, Classical.choice, Quot.sound} \\
Leading ideal monotonicity & \texttt{leadIdeal\_mono} & \texttt{propext, Classical.choice, Quot.sound} \\
Lifted generator approx. & \texttt{liftGenerators\_span\_approx} & \texttt{propext, Classical.choice, Quot.sound} \\
Hilbert's Basis Theorem & \texttt{hilbert\_basis} & \texttt{propext, Classical.choice, Quot.sound} \\
Multivariate Hilbert Basis & \texttt{hilbert\_basis\_mv} & \texttt{propext, Classical.choice, Quot.sound} \\
Monotone subseq. in $\mathbb{N}$ & \texttt{exists\_nondec\_subseq} & \texttt{propext, Classical.choice, Quot.sound} \\
Dickson (sequence form) & \texttt{dickson\_seq} & \texttt{propext, Classical.choice, Quot.sound} \\
Dickson (finite basis form) & \texttt{dickson\_fin\_basis} & \texttt{propext, Classical.choice, Quot.sound} \\
Dickson (finite antichains) & \texttt{dickson\_antichain} & \texttt{propext, Classical.choice, Quot.sound} \\
Dickson (monomial ideals) & \texttt{dickson\_monomial\_ideal} & \texttt{propext, Classical.choice, Quot.sound} \\
Dickson (minimal elements) & \texttt{dickson\_minimal\_finite} & \texttt{propext, Classical.choice, Quot.sound} \\
$\mathbb{Z}$ is a PID & \texttt{int\_isPrincipal} & \texttt{propext, Classical.choice, Quot.sound} \\
$\mathbb{Z}$ is Noetherian & \texttt{int\_isNoetherian} & \texttt{propext, Classical.choice, Quot.sound} \\
$\mathbb{Z}[X]$ is Noetherian & \texttt{intPoly\_isNoetherian} & \texttt{propext, Classical.choice, Quot.sound} \\
$\mathbb{Z}[X, Y]$ is Noetherian & \texttt{intPoly2\_isNoetherian} & \texttt{propext, Classical.choice, Quot.sound} \\
$\mathbb{Z}[X_1, \dots, X_k]$ is Noetherian & \texttt{intIterPoly\_isNoetherian} & \texttt{propext, Classical.choice, Quot.sound} \\
$R[X_0, X_1, \dots]$ non-Noeth. & \texttt{infPoly\_not\_isNoetherian} & \texttt{propext, Classical.choice, Quot.sound} \\
$\mathbb{Z}[X_0, X_1, \dots]$ non-Noeth. & \texttt{intInfPoly\_not\_isNoetherian} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete Lean~4.37.1 kernel axiom audit of all 30 declarations in \texttt{HilbertBasis.lean} (namespace \texttt{HilbertBasis}; verbatim transcript in \texttt{anc/verification.log}). Totals: 24 declarations using \texttt{[propext, Classical.choice, Quot.sound]}, 2 using \texttt{[propext, Quot.sound]}, 2 using \texttt{[propext]}, 2 using no axioms, and 0 using \texttt{sorryAx} or custom axioms.}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}). No human author is claimed, and this submission is made purely as an open AI-assisted formalization artifact for community review.

\end{document}